\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{graphicx}
\usepackage{xcolor}
\usepackage{authblk}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage{mathrsfs}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,pdftitle={Octonionic E8 Shells and the Hopf Decomposition of the Gosset Polytope},pdfauthor={Daniele Corradetti}]{hyperref}

\numberwithin{equation}{section}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}

\newtheorem{lemma}{Lemma}[section]

\theoremstyle{definition}
\newtheorem{definition}[lemma]{Definition}

\renewcommand{\OE}{\mathcal{O}}
\newcommand{\OEprim}{\OE^{\mathrm{prim}}}
\newcommand{\bbO}{\mathbb{O}}
\newcommand{\bbH}{\mathbb{H}}
\newcommand{\bbZ}{\mathbb{Z}}
\newcommand{\bbQ}{\mathbb{Q}}
\newcommand{\bbR}{\mathbb{R}}
\newcommand{\bbN}{\mathbb{N}}
\newcommand{\WE}{W(E_8)}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\Nrm}{\operatorname{N}}

\newcommand{\twoT}{2T}
\newcommand{\cert}[1]{\nolinkurl{#1}}
\title{Octonionic \texorpdfstring{$E_8$}{E8} Shells and the Hopf Decomposition of the Gosset Polytope}

\author[1,2]{Daniele Corradetti\thanks{\href{mailto:danielecorradetti@tecnico.ulisboa.pt}{danielecorradetti@tecnico.ulisboa.pt}}}
\affil[1]{Grupo de F\'isica Matem\'atica, Instituto Superior T\'ecnico, Av.~Rovisco Pais, 1049-001 Lisboa, Portugal}
\affil[2]{Departamento de Matem\'atica, Universidade do Algarve, Campus de Gambelas, 8005-139 Faro, Portugal}

\date{}

\begin{document}
\maketitle

\begin{abstract}
The integral octonions discovered by Coxeter form a lattice isometric to
$E_8$, and their norm shells give rise to a natural arithmetic
stratification of the most symmetric lattice in eight dimensions. In this
work we follow this stratification shell by shell and show that the first
layers of the tower are single orbits of the Weyl group, realising in turn
the Gosset polytope, the Elte polytopes $2_{41}$ and $1_{42}$ and the
rectified Gosset polytope, while the first shell that splits into two
distinct orbits is the seventh. Along the way we construct explicitly the
octonionic order, with a multiplication table for which closure and
integrality are certified. As a geometric counterpart we present a
closed-form decomposition of the $240$ roots of $E_8$ into ten $24$-cells,
obtained from the diagonal action of the binary tetrahedral group on pairs
of quaternions, and we show that its ten blocks are exactly the fibres of
the quaternionic Hopf map over the vertices of a five-dimensional
cross-polytope. Every numerical statement is backed by exact-arithmetic
certificates in a public supplement.
\end{abstract}

\par\smallskip


\section{Introduction and Motivations}\label{sec:intro}

The exceptional lattice $E_8$ sits at one of the densest crossroads of
modern mathematics and mathematical physics. It is the unique even
unimodular positive definite lattice of rank eight~\cite{Serre}, the
densest sphere packing in its dimension~\cite{Viazovska}, the root lattice
of the largest exceptional simple Lie algebra, and its $240$ minimal
vectors are the vertices of the Gosset polytope
$4_{21}$~\cite{Gosset1900,CoxeterRP}. Each of these incarnations has been
explored extensively and, as a consequence, the literature on $E_8$ is
vast and scattered. One aspect that runs across all of them, but that is
rarely presented in a single coherent narrative, is the layered arithmetic
structure that $E_8$ enjoys when it is regarded as a ring of integral
octonions.

The reading of $E_8$ closest to algebra goes back to
Dickson~\cite{Dickson1919} and, in its definitive form, to
Coxeter~\cite{Coxeter1946}: the real octonion algebra $\bbO$ contains
maximal orders of \emph{integral octonions}, nowadays also called
\emph{octavians}~\cite{ConwaySmith}, whose $240$ units form a root system
of type $E_8$ and whose norm form makes them a rescaled copy of the $E_8$
lattice~\cite{Baez}. Inside such an order $\OE$ the norm shells
\begin{equation}\label{eq:shell-defn}
  \OE(n) \;=\; \{\, x \in \OE \,:\, \Nrm(x) = n \,\},
  \qquad n \in \bbN,
\end{equation}
provide an arithmetic stratification of the lattice in which every layer
is a finite set of integral octonions lying on a sphere of fixed radius.
The first layer is the set of units, i.e. the vertices of $4_{21}$.
What is striking, although classically observed only in piecewise form,
is that the next layers of this tower realise further uniform polytopes of
Gosset and Elte~\cite{Elte1912}. The second shell has $2160$ elements, the
number of vertices of $2_{41}$; the third shell has $6720$ elements, the
number of edges of $4_{21}$; and the \emph{primitive} part of the fourth
shell, namely
\begin{equation}\label{eq:prim-defn}
  \OEprim(4) \;=\; \OE(4) \setminus 2\,\OE(1),
\end{equation}
has $17280$ elements, the number of vertices of $1_{42}$. The identity
$17520 = 17280 + 240$, where $17520$ is the total number of elements of
norm four and $240$ the number of doubled units, is the arithmetic shadow
of an honest geometric identification.

In this work we make these coincidences into theorems, and we push the
analysis one step further. The tool is elementary but powerful: every
orbit of the Weyl group $\WE$ meets the closed fundamental chamber in
exactly one point, so that the orbits of a shell correspond to the
dominant weights of the prescribed length, and the stabilizers are the
parabolic subgroups attached to sub-diagrams of the Dynkin diagram. Since
all the entries of the inverse Cartan matrix of $E_8$ are positive
integers, the classification of the first shells becomes a short
arithmetic exercise. The resulting picture, for the first eight shells,
is summarised in Table~\ref{tab:shell-tower}. Intriguingly, the primitive
part of the shell is a single $\WE$-orbit for every $n\le 8$ except
$n=7$, where two orbits of different shape, with stabilizers of type
$A_1\times A_6$ and $E_6$, appear for the first time.

\begin{table}[t]
\centering
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{rrlrll}
\toprule
$n$ & $|\OE(n)|$ & dominant weight & orbit size & stabilizer & polytope \\
\midrule
$1$ & $240$    & $\omega_8$            & $240$     & $W(E_7)$            & $4_{21}$ \\
$2$ & $2160$   & $\omega_1$            & $2160$    & $W(D_7)$            & $2_{41}$ \\
$3$ & $6720$   & $\omega_7$            & $6720$    & $W(E_6\times A_1)$  & rectified $4_{21}$ \\
$4$ & $17520$  & $\omega_2$            & $17280$   & $W(A_7)$            & $1_{42}$ \\
    &          & $2\omega_8$           & $240$     & $W(E_7)$            & $2\cdot 4_{21}$ (imprimitive) \\
$5$ & $30240$  & $\omega_1+\omega_8$   & $30240$   & $W(D_6)$            & \\
$6$ & $60480$  & $\omega_6$            & $60480$   & $W(D_5\times A_2)$  & \\
$7$ & $82560$  & $\omega_3$            & $69120$   & $W(A_1\times A_6)$  & \\
    &          & $\omega_7+\omega_8$   & $13440$   & $W(E_6)$            & \\
$8$ & $140400$ & $\omega_2+\omega_8$   & $138240$  & $W(A_6)$            & \\
    &          & $2\omega_1$           & $2160$    & $W(D_7)$            & $2\cdot 2_{41}$ (imprimitive) \\
\bottomrule
\end{tabular}
\caption{\emph{Synoptic table of the first eight octonionic shells of
$E_8$. The cardinality is $|\OE(n)|=240\,\sigma_3(n)$; each row lists a
$\WE$-orbit contained in the shell through its dominant representative
(Bourbaki numbering), its size, its stabilizer and, when classical, the
name of the corresponding orbit polytope. The rows $n\le4$ are the content
of Theorem~\ref{thm:D}, the rows $5\le n\le 8$ of
Theorem~\ref{thm:E}.}}\label{tab:shell-tower}
\end{table}

The second viewpoint developed in this work is geometric. Out of the
wealth of structural features of $4_{21}$, we focus on a single one: the
partition of its $240$ vertices into ten $24$-cells. This decomposition
was noticed by Dixon~\cite{Dixon} and by Sadoc and
Mosseri~\cite{SadocMosseri1993,SadocMosseri1999}, who obtained it from a
discrete version of the quaternionic Hopf fibration $S^7\to S^4$, and it
has been described in elementary terms by Altschuler and
P\'erez-Garrido~\cite{AltschulerPerez}. Discrete Hopf bundles had been
introduced earlier by Manton~\cite{Manton}, who used a $24$-point
discretisation of $S^3$ as the total space of a discrete version of the
Hopf bundle $S^3\to S^2$. The same decomposition can also be read, more
combinatorially, as an exact cover of the root system $R(E_8)$ by ten
copies of the root system $D_4$, whose root polytope is the $24$-cell. In
this work we give a closed form of the decomposition in which the only
datum is a unit of the quaternion group $Q_8$: eight of the ten blocks
are orbits of the diagonal action of the binary tetrahedral group $\twoT$
on $\bbH\times\bbH$, and the remaining two are the root systems of the two
quaternionic factors. We then show that the ten blocks are \emph{exactly}
the fibres of the quaternionic Hopf map restricted to the roots, and that
the ten base points are the vertices of a regular cross-polytope inscribed
in $S^4$.

\medskip\noindent
\textbf{Contribution.}
In this work we prove, with exact arithmetic and reproducible
certificates, the following results.
\begin{enumerate}[label=(\roman*),itemsep=1pt]
\item \emph{Octonionic model} (Theorem~\ref{thm:A}). An explicit order of
  integral octonions, given by a multiplication table and a list of $240$
  units, is a maximal order whose trace form makes it an even unimodular
  lattice, hence isometric to $E_8$.
\item \emph{Shell counts} (Theorems~\ref{thm:B} and~\ref{thm:C}). The
  shells and the primitive shells of $\OE$ are counted by the divisor
  function $\sigma_3$ and by its M\"obius inversion.
\item \emph{Gosset and Elte shells} (Theorem~\ref{thm:D}). The shells
  $\OE(1)$, $\OE(2)$, $\OE(3)$ and $\OEprim(4)$ are single $\WE$-orbits,
  realising $4_{21}$, $2_{41}$, the rectified $4_{21}$ and $1_{42}$.
\item \emph{Beyond the fourth shell} (Theorem~\ref{thm:E}). The orbit
  decomposition of the shells $\OE(5),\dots,\OE(8)$; the seventh shell is
  the first whose primitive part splits.
\item \emph{Ten $24$-cells} (Theorem~\ref{thm:F}). An explicit partition of
  $R(E_8)$ into ten $D_4$ root subsystems parameterised by $Q_8$.
\item \emph{Hopf fibres} (Theorem~\ref{thm:G}). The ten blocks are the
  fibres of the quaternionic Hopf map, and the base points are the ten
  vertices of the regular cross-polytope in $\bbR^5$.
\end{enumerate}
Results (i)--(iii) are classical in substance, and we claim novelty only
for their unified and fully certified presentation; to our knowledge, the
statements (iv) and (vi), in the form given here, have not appeared
explicitly in the literature.

\medskip\noindent
\textbf{Plan of the paper.}
In Section~\ref{sec:octavians} we review the lattice $E_8$, construct the
octonionic order and count its shells. In Section~\ref{sec:shells} we
identify the shells with Weyl orbits, first for $n\le4$ and then for
$5\le n\le 8$. In Section~\ref{sec:hopf} we construct the ten-$24$-cell
decomposition of the Gosset polytope and interpret it as a discrete Hopf
fibration. Section~\ref{sec:reproducibility} describes the computational
certification, and Section~\ref{sec:conclusion} collects open problems and
future developments.

\section{The Octavian Order and the \texorpdfstring{$E_8$}{E8} Lattice}\label{sec:octavians}

In this section we fix our conventions and present the arithmetic object
of the paper. The lattice $E_8$ can be described in many equivalent ways,
and part of the charm of the subject lies precisely in the passage from
one description to another. We use two of them: the \emph{standard model}
in coordinates, which is the natural setting for Weyl groups and root
systems, and the \emph{octonionic model}, which is the natural setting
for norms and shells. The bridge between them is the classical uniqueness
of even unimodular lattices in rank eight.

\subsection{The standard model and its theta series}

We fix once and for all the standard model of $E_8$,
\begin{equation}\label{eq:E8-defn}
  E_8 \;=\; \Bigl\{\, x \in \bbZ^8 \cup
  \bigl(\bbZ + \tfrac{1}{2}\bigr)^8
  \;:\; \textstyle\sum_i x_i \in 2\bbZ \,\Bigr\},
\end{equation}
equipped with the Euclidean inner product $\langle\cdot,\cdot\rangle$.
It is an even unimodular lattice, i.e. $\langle x,x\rangle\in 2\bbZ$ for
every $x$ and the Gram matrix of any basis has determinant one. The roots
of $E_8$, that is the vectors of squared length two, form the root system
$R(E_8)$ of $240$ elements: the $112$ vectors $\pm e_a\pm e_b$ with
$a<b$, and the $128$ vectors $\frac12(\pm1,\dots,\pm1)$ with an even
number of minus signs. Their convex hull is the Gosset polytope $4_{21}$.
The theta series of $E_8$ is
\begin{equation}\label{eq:theta}
  \Theta_{E_8}(q) \;=\;
  \sum_{x \in E_8} q^{\langle x, x\rangle/2}
  \;=\; E_4(q) \;=\;
  1 + 240\sum_{n\ge 1} \sigma_3(n)\, q^n,
\end{equation}
where $E_4$ is the normalised Eisenstein series of weight four and
$\sigma_3(n) = \sum_{d\mid n} d^3$. The identity~\eqref{eq:theta} is a
consequence of the fact that the space of modular forms of weight four
for $\mathrm{SL}_2(\bbZ)$ is one-dimensional~\cite[Ch.~VII]{Serre}, and
we will use it as a black box.

For the Weyl group we adopt the Bourbaki numbering of the simple
roots~\cite[Planche~VII]{Bourbaki}: with respect to the standard basis
$e_1,\dots,e_8$ of $\bbR^8$,
\begin{equation}\label{eq:simple-roots}
  \alpha_1 = \tfrac12\bigl(e_1+e_8-e_2-e_3-e_4-e_5-e_6-e_7\bigr),\quad
  \alpha_2 = e_1+e_2,\quad
  \alpha_k = e_{k-1}-e_{k-2}\ \ (3\le k\le 8),
\end{equation}
so that the branch node of the Dynkin diagram is $\alpha_4$, the node
$\alpha_2$ is attached to it, and the chain is
$\alpha_1,\alpha_3,\alpha_4,\dots,\alpha_8$. The fundamental weights
$\omega_1,\dots,\omega_8$ are defined by
$\langle\omega_i,\alpha_j\rangle=\delta_{ij}$; since $E_8$ is unimodular
they belong to the lattice itself, and the four that will be relevant in
the following are
\begin{equation}\label{eq:weights}
  \omega_8 = e_7+e_8,\qquad
  \omega_1 = 2e_8,\qquad
  \omega_7 = e_6+e_7+2e_8,\qquad
  \omega_2 = \tfrac12\bigl(e_1+\dots+e_7+5e_8\bigr),
\end{equation}
of squared lengths $2$, $4$, $6$ and $8$ respectively. It is worth noting
that $\omega_8$ is the highest root.

\subsection{Integral octonions}

We now turn to the octonionic side. Let $\bbO$ be the real octonion
algebra with basis $e_0=1,e_1,\dots,e_7$ and multiplication defined by
$e_a^2=-1$ for $a\ge1$ and by
\begin{equation}\label{eq:fano}
  e_a\,e_{a+1} = e_{a+3}, \qquad a \in \bbZ/7\bbZ,
\end{equation}
together with its cyclic consequences, i.e. $e_ae_b=e_c=-e_be_a$ for
every \emph{line} $\{a,b,c\}$ in the list
$\{1,2,4\},\{2,3,5\},\{3,4,6\},\{4,5,7\},\{5,6,1\},\{6,7,2\},\{7,1,3\}$
of the Fano plane. As usual we write $\bar x$ for the octonionic
conjugate, $\Nrm(x)=x\bar x$ for the norm and $\Tr(x)=x+\bar x$ for the
trace. The norm is multiplicative and its polarisation is the
\emph{trace form}
\begin{equation}\label{eq:trace-form}
  \langle x,y\rangle_{\Tr} \;=\; \Tr(x\bar y)
  \;=\; \Nrm(x+y)-\Nrm(x)-\Nrm(y),
\end{equation}
which in our basis is twice the Euclidean inner product of the
coordinates.

In order to obtain a ring of integral octonions one would naively take
all half-sums $\frac12(\pm e_a\pm e_b\pm e_c\pm e_d)$ supported on the
quadruples $\{0\}\cup L$, with $L$ a line, and on their complements. This
choice, which goes back to Kirmse, gives $240$ elements of norm one, but
it is \emph{not} closed under multiplication, as was observed by
Coxeter~\cite{Coxeter1946}; for instance, with our table~\eqref{eq:fano},
the product of $\frac12(1-e_1-e_2-e_4)$ and $\frac12(e_1+e_3+e_4+e_5)$ is
$\frac12(1+e_3+e_4-e_7)$, whose support $\{0,3,4,7\}$ is not of the
prescribed form. The remedy, which in essence is Coxeter's, consists in
exchanging the roles of $e_0$ and of one of the imaginary units. Let
\begin{equation}\label{eq:triples}
  \mathcal{T} \;=\; \bigl\{\{1,2,4\},\{1,3,7\},\{1,5,6\},
  \{2,3,6\},\{2,5,7\},\{3,4,5\},\{4,6,7\}\bigr\},
\end{equation}
i.e. the three lines through $e_1$ together with the complements, inside
$\{2,\dots,7\}$, of the four lines not passing through $e_1$.

\begin{definition}\label{def:octavians}
The \emph{octavian order} $\OE\subset\bbO$ is the $\bbZ$-span of the
following $240$ octonions of norm one:
\begin{equation}\label{eq:units}
\begin{gathered}
  \pm e_a \ \ (0\le a\le 7),\qquad
  \tfrac12\bigl(\pm 1\pm e_a\pm e_b\pm e_c\bigr)\ \ (\{a,b,c\}\in\mathcal T),\\[2pt]
  \tfrac12\bigl(\pm e_p\pm e_q\pm e_r\pm e_s\bigr)\ \
  (\{p,q,r,s\}=\{1,\dots,7\}\setminus t,\ t\in\mathcal T),
\end{gathered}
\end{equation}
with all choices of signs.
\end{definition}

The three families in~\eqref{eq:units} contain $16$, $112$ and $112$
elements respectively. The following theorem collects the properties of
$\OE$ that will be used in the rest of the paper; in substance it is due
to Coxeter~\cite{Coxeter1946}, see also~\cite{ConwaySmith,Baez}, but we
prefer to state it for the explicit model of
Definition~\ref{def:octavians}.

\begin{theorem}\label{thm:A}
The lattice $\OE$ is a subring of $\bbO$ containing $1$, on which the
norm and the trace take integral values. Its set of elements of norm one
is the set~\eqref{eq:units}, which is closed under multiplication. The
pair $(\OE,\langle\cdot,\cdot\rangle_{\Tr})$ is an even unimodular
positive definite lattice of rank eight, hence it is isometric to the
standard model~\eqref{eq:E8-defn}; under any such isometry
\begin{equation}\label{eq:dictionary}
  \Nrm(x) = n \quad\Longleftrightarrow\quad \text{$x$ has squared length $2n$},
\end{equation}
and the units of $\OE$ correspond to the roots $R(E_8)$. Finally, $\OE$
is a maximal order of $\bbO$.
\end{theorem}

\begin{proof}
Since $1\in\OE$ by construction, closure under multiplication is a finite
verification: it is enough to check that the $64$ products of the
elements of a $\bbZ$-basis of $\OE$ lie in $\OE$, and this is done in
exact rational arithmetic in the certificate
\cert{independent_verification.json}, which also checks that the
$240\times240$ products of the elements in~\eqref{eq:units} remain in the
same set. The trace form is integral on the generators~\eqref{eq:units},
hence on $\OE$, and it is even because
$\langle x,x\rangle_{\Tr}=2\Nrm(x)$. Integrality of the norm then follows
from $\Nrm(x+y)=\Nrm(x)+\Nrm(y)+\langle x,y\rangle_{\Tr}$, and
integrality of the trace from $\Tr(x)=\langle x,1\rangle_{\Tr}$. A
direct computation of the Gram matrix of $\langle\cdot,\cdot\rangle_{\Tr}$
on a $\bbZ$-basis gives determinant one, so that $\OE$ is even and
unimodular. By the classical uniqueness of even unimodular positive
definite lattices in rank eight~\cite[Ch.~V]{Serre} it is isometric to
$E_8$, and since the trace form is the polarisation of the norm, the dictionary
\eqref{eq:dictionary} follows; in particular the units correspond to the
$240$ roots, so that~\eqref{eq:units} is the complete list of elements of
norm one. As for maximality, if $\OE'\supseteq\OE$ is an order, every
element of $\OE'$ has integral norm and trace, so that the trace form is
integral on $\OE'$ and $\OE'$ is contained in the dual lattice of $\OE$,
which coincides with $\OE$ by unimodularity.
\end{proof}

It is of paramount importance to notice that two different
normalisations are in play. On $\OE$ the elements of minimal norm have
$\Nrm(x)=1$, whereas the roots of the standard model have squared length
two; the bilinear form $\frac12\Tr(x\bar y)$, which is the honest
Euclidean inner product of the coordinates, takes values in
$\frac12\bbZ$ on $\OE$, while the trace form $\Tr(x\bar y)$ is integral.
Throughout the paper we always state in which of the two models a claim
is made, and we move from one to the other through~\eqref{eq:dictionary}.

\subsection{Shell counts and primitive shells}

The theta series identity~\eqref{eq:theta} translates directly into an
exact shell-count formula for the octavian order.

\begin{theorem}\label{thm:B}
For every $n \ge 1$,
\begin{equation}\label{eq:shellcount}
  |\OE(n)| \;=\; 240\,\sigma_3(n).
\end{equation}
\end{theorem}

\begin{proof}
By~\eqref{eq:dictionary}, the number of elements of $\OE$ of norm $n$
equals the number of vectors of $E_8$ of squared length $2n$, which is
the coefficient of $q^n$ in $\Theta_{E_8}$. By~\eqref{eq:theta} this
coefficient is $240\,\sigma_3(n)$.
\end{proof}

The formula~\eqref{eq:shellcount} accounts for every shell, but the
geometric content of the paper concerns the \emph{primitive} part of each
shell, namely the set
\begin{equation}\label{eq:primitive}
  \OEprim(n) \;=\; \{\, x \in \OE(n) \,:\, x \notin m\,\OE \text{ for every integer } m > 1\,\}.
\end{equation}

\begin{theorem}\label{thm:C}
For every $n \ge 1$,
\begin{equation}\label{eq:primcount}
  |\OEprim(n)| \;=\;
  \sum_{d^2 \mid n} \mu(d)\, 240\,\sigma_3(n/d^2),
\end{equation}
where $\mu$ is the M\"obius function. In particular
$|\OEprim(n)|=240\,\sigma_3(n)$ for $n=1,2,3,5,6,7$, while
$|\OEprim(4)|=17280$ and $|\OEprim(8)|=138240$.
\end{theorem}

\begin{proof}
Every non-zero $x\in\OE$ can be written uniquely as $x=d\,y$ with $d\ge1$
an integer and $y$ primitive; if $\Nrm(x)=n$ then $\Nrm(y)=n/d^2$. Hence
$|\OE(n)|=\sum_{d^2\mid n}|\OEprim(n/d^2)|$, and the M\"obius inversion
formula over the divisors $d$ with $d^2\mid n$ gives~\eqref{eq:primcount}.
The numerical values follow by direct evaluation, e.g.
$|\OEprim(4)|=240\,(\sigma_3(4)-\sigma_3(1))=240\cdot72$, and they agree
with an independent enumeration recorded in the certificate
\cert{e8_primitive_shell_counts_N20.json}.
\end{proof}

The case $n=4$ is the relevant one for the Elte polytope $1_{42}$. The
fourth shell has $240\,\sigma_3(4)=17520$ elements, and the doubled units
$2\,\OE(1)$ contribute $240$ of them. The identity $17520=17280+240$
explains, at the arithmetic level, why $1_{42}$ corresponds to the
primitive fourth shell rather than to the entire one; the same phenomenon
reappears at $n=8$, where the imprimitive part is $2\,\OE(2)$.

\section{Gosset and Elte Polytopes as Octonionic Shells}\label{sec:shells}

We now show that the shells of the previous section are not merely of
the right size: they coincide, as point configurations, with orbits of
the Weyl group through dominant weights. Since $\WE$ is generated by the
reflections in the roots, it preserves $E_8$ and the squared length, and
therefore it permutes the elements of each shell; moreover it preserves
primitivity, because it acts by lattice automorphisms. Through the
isometry of Theorem~\ref{thm:A} we may and will work in the standard
model, where a shell $\OE(n)$ becomes the set of vectors of squared
length $2n$.

\subsection{Dominant weights and parabolic stabilizers}

Recall that a vector $v\in\bbR^8$ is \emph{dominant} if
$\langle v,\alpha_i\rangle\ge0$ for $i=1,\dots,8$, i.e. if it lies in the
closed fundamental chamber. The following classical facts are the only
tools from the theory of reflection groups that we need.

\begin{lemma}\label{lem:chamber}
Every $\WE$-orbit in $\bbR^8$ contains exactly one dominant vector. If
$v=\sum_i c_i\,\omega_i$ is dominant, its stabilizer in $\WE$ is the
parabolic subgroup $W_J$ generated by the simple reflections $s_j$ with
$j\in J=\{j:c_j=0\}$, i.e. the Weyl group of the sub-diagram of the Dynkin
diagram spanned by the nodes in $J$. Moreover, $v\in E_8$ if and only if
all the $c_i$ are integers.
\end{lemma}

\begin{proof}
The first two statements hold for every finite reflection group and are
proved, for instance, in~\cite[\S1.12]{Humphreys}. The last statement
follows from the fact that the weight lattice of $E_8$, i.e. the dual of
the root lattice, coincides with the root lattice itself, since $E_8$ is
unimodular.
\end{proof}

As an implication of Lemma~\ref{lem:chamber}, the orbit of a dominant
$v=\sum_i c_i\omega_i$ has cardinality $|\WE|/|W_J|$, with
$|\WE|=696\,729\,600$, and the classification of the orbits contained in
a shell of squared length $2n$ amounts to the classification of the
non-negative integer vectors $c=(c_1,\dots,c_8)$ satisfying
\begin{equation}\label{eq:quadratic}
  Q(c) \;=\; \sum_{i,j} c_i\,c_j\,\langle\omega_i,\omega_j\rangle \;=\; 2n .
\end{equation}
The matrix $\bigl(\langle\omega_i,\omega_j\rangle\bigr)$ is the inverse of
the Cartan matrix of $E_8$, which is recorded in~\cite[Planche~VII]{Bourbaki}.
All its entries are positive integers not smaller than $2$, and its
diagonal entries are
\begin{equation}\label{eq:diag-inverse}
  \bigl(\langle\omega_i,\omega_i\rangle\bigr)_{i=1}^{8}
  \;=\; (4,\,8,\,14,\,30,\,20,\,12,\,6,\,2).
\end{equation}
In particular every fundamental weight $\omega_i$ lies in the shell
$\OE(n_i)$ with $(n_1,\dots,n_8)=(2,4,7,15,10,6,3,1)$; we cannot help but
observe that all the fundamental weights already lie in the lattice with
no rescaling, so that every orbit polytope $\WE\cdot\omega_i$ is, quite
literally, a layer of the octonionic tower.

\subsection{The first four shells}

We are now ready to identify the first four shells.

\begin{theorem}\label{thm:D}
In the standard model, the shells $\OE(1)$, $\OE(2)$, $\OE(3)$ and the
primitive shell $\OEprim(4)$ are single $\WE$-orbits, namely
\begin{equation}\label{eq:four-orbits}
  \OE(1)=\WE\cdot\omega_8,\qquad
  \OE(2)=\WE\cdot\omega_1,\qquad
  \OE(3)=\WE\cdot\omega_7,\qquad
  \OEprim(4)=\WE\cdot\omega_2 .
\end{equation}
As point configurations they are the vertex sets of the Gosset polytope
$4_{21}$, of the Elte polytopes $2_{41}$ and $1_{42}$, and of the
rectified Gosset polytope, respectively. More precisely, the third shell
is the set
\begin{equation}\label{eq:edges}
  \OE(3) \;=\; \{\,\alpha+\beta \,:\, \alpha,\beta\in R(E_8),\ \langle\alpha,\beta\rangle=1\,\},
\end{equation}
and the map sending an edge $\{\alpha,\beta\}$ of $4_{21}$ to
$\alpha+\beta$ is a bijection between the $6720$ edges of $4_{21}$ and
$\OE(3)$.
\end{theorem}

\begin{proof}
By~\eqref{eq:weights} the weights $\omega_8,\omega_1,\omega_7,\omega_2$
have squared lengths $2,4,6,8$, so that they lie in the shells
$\OE(1),\OE(2),\OE(3),\OE(4)$ respectively; moreover $\omega_2$ is
primitive, since $\omega_2/m$ has coordinates outside $\frac12\bbZ$ for every integer $m>1$. Hence each orbit in
\eqref{eq:four-orbits} is contained in the corresponding shell. By
Lemma~\ref{lem:chamber} the stabilizers are the parabolic subgroups
obtained by deleting one node of the Dynkin diagram: deleting $\alpha_8$
leaves $E_7$, deleting $\alpha_1$ leaves $D_7$, deleting $\alpha_7$ leaves
$E_6\times A_1$, and deleting $\alpha_2$ leaves the chain
$\alpha_1,\alpha_3,\dots,\alpha_8$ of type $A_7$. Since
\begin{equation}\label{eq:weyl-orders}
  |W(E_7)| = 2\,903\,040,\quad
  |W(D_7)| = 322\,560,\quad
  |W(E_6\times A_1)| = 103\,680,\quad
  |W(A_7)| = 40\,320,
\end{equation}
the four orbits have $240$, $2160$, $6720$ and $17280$ elements. By
Theorems~\ref{thm:B} and~\ref{thm:C} these are exactly the cardinalities
of $\OE(1)$, $\OE(2)$, $\OE(3)$ and $\OEprim(4)$, and an orbit contained in
a finite set of the same cardinality coincides with it.

The identification with the classical polytopes is now a matter of
definitions: in Coxeter's notation the polytopes $4_{21}$, $2_{41}$ and
$1_{42}$ are the orbit polytopes of the three end nodes of the Dynkin
diagram~\cite{CoxeterRP}, i.e. of $\omega_8$, $\omega_1$ and $\omega_2$.
As for the third shell, if $\langle\alpha,\beta\rangle=1$ then
$\alpha+\beta$ has squared length $2+2+2=6$, so that the map
$\{\alpha,\beta\}\mapsto\alpha+\beta$ sends the edges of $4_{21}$ into
$\OE(3)$. The map is $\WE$-equivariant and $\OE(3)$ is a single orbit,
hence it is surjective; on the other hand $4_{21}$ has
$240\cdot56/2=6720$ edges, since each root has exactly $56$ neighbours
at inner product one, so that the map is a bijection. The set
$\frac12\OE(3)$ is thus the set of edge midpoints of $4_{21}$, i.e. the
vertex set of the rectified Gosset polytope, and $\omega_7=\omega_8+
(e_6+e_8)$ is indeed the sum of two roots at inner product one.
\end{proof}

The proof above is entirely conceptual. Nevertheless, each of the four
identities~\eqref{eq:four-orbits} has also been verified independently,
by a breadth-first enumeration of the orbit through repeated simple
reflections and a comparison with a direct enumeration of the shell; the
results are recorded in the certificates \cert{elte_421_shell1.json},
\cert{elte_241_shell2.json}, \cert{elte_e8shell3.json},
\cert{elte_142_primitive_shell4.json} and
\cert{independent_verification.json}. It is worth stating here that we
treat the polytopes of Gosset and Elte as $\WE$-orbit polytopes; the
identification of the full face lattices, while classical, is not needed
for the shell-stratification picture and is not pursued here.

\subsection{Beyond the fourth shell}

The same method extends without effort to the next shells, and it is
here that the tower ceases to be a sequence of single orbits.

\begin{theorem}\label{thm:E}
For $5\le n\le 8$ the $\WE$-orbits contained in $\OE(n)$ are the
following:
\begin{equation}\label{eq:higher-orbits}
\begin{aligned}
  \OE(5) &= \WE\cdot(\omega_1+\omega_8), &
  \OE(6) &= \WE\cdot\omega_6, \\
  \OE(7) &= \WE\cdot\omega_3 \;\sqcup\; \WE\cdot(\omega_7+\omega_8), &
  \OE(8) &= \WE\cdot(\omega_2+\omega_8) \;\sqcup\; \WE\cdot 2\omega_1,
\end{aligned}
\end{equation}
with orbit sizes and stabilizers as in Table~\ref{tab:shell-tower}. In
particular the primitive shell $\OEprim(n)$ is a single $\WE$-orbit for
every $1\le n\le 8$ with $n\ne7$, while $\OEprim(7)=\OE(7)$ is the union
of two orbits, of sizes $69120$ and $13440$.
\end{theorem}

\begin{proof}
By Lemma~\ref{lem:chamber} we have to find the non-negative integer
solutions of~\eqref{eq:quadratic} with $2n\le16$. Since every entry of
the inverse Cartan matrix is at least $2$, we have
$Q(c)\ge2\,(\sum_ic_i)^2$, hence $\sum_ic_i\le2$, and it remains to
inspect the single weights $\omega_i$ and the sums $\omega_i+\omega_j$.
Using~\eqref{eq:diag-inverse} and the off-diagonal entries
$\langle\omega_1,\omega_8\rangle=2$, $\langle\omega_2,\omega_8\rangle=3$
and $\langle\omega_7,\omega_8\rangle=3$, one finds that the solutions with
$5\le n\le8$ are exactly
\begin{equation}\label{eq:solutions}
  \omega_1+\omega_8\ (n=5),\quad
  \omega_6\ (n=6),\quad
  \omega_3,\ \omega_7+\omega_8\ (n=7),\quad
  \omega_2+\omega_8,\ 2\omega_1\ (n=8),
\end{equation}
all the other single weights and sums of two weights having either
$Q(c)>16$ or $Q(c)\le8$, in which case they belong to the first four
shells and appear in Theorem~\ref{thm:D} and Table~\ref{tab:shell-tower}. The stabilizers
are read off from the Dynkin diagram as in the proof of
Theorem~\ref{thm:D}: removing $\{\alpha_1,\alpha_8\}$ leaves $D_6$,
removing $\alpha_6$ leaves $D_5\times A_2$, removing $\alpha_3$ leaves
$A_1\times A_6$, removing $\{\alpha_7,\alpha_8\}$ leaves $E_6$, removing
$\{\alpha_2,\alpha_8\}$ leaves $A_6$ and removing $\alpha_1$ leaves $D_7$.
Dividing $|\WE|$ by the orders of these groups gives the orbit sizes of
Table~\ref{tab:shell-tower}, and in each case their sum equals
$240\,\sigma_3(n)$, namely $30240$, $60480$, $82560=69120+13440$ and
$140400=138240+2160$, in accordance with Theorem~\ref{thm:B}. Among the
solutions~\eqref{eq:solutions} only $2\omega_1$ is imprimitive, which
proves the last claim.
\end{proof}

The theorem is quite surprising at first sight, since the arithmetic
of~\eqref{eq:shellcount} gives no hint that the seventh shell should
behave differently from the sixth or the eighth. The explanation is
purely Lie-theoretic: $n=7$ is the first value for which the quadratic
form~\eqref{eq:quadratic} has two primitive dominant solutions, one
coming from the fundamental weight $\omega_3$, whose squared length $14$
is given by~\eqref{eq:diag-inverse}, and one from the sum
$\omega_7+\omega_8$ of the weights of the first and of the third layer of
the tower. The
orbit decomposition~\eqref{eq:higher-orbits} has also been verified by
brute force, reducing every element of each shell to the fundamental
chamber, in the certificate \cert{independent_verification.json}.

\section{Hopf Decomposition of the Gosset Polytope}\label{sec:hopf}

We now leave the tower of shells and turn our attention to its first
layer, the Gosset polytope $4_{21}$, in order to present the central
geometric construction of the paper: an explicit partition of its $240$
vertices into ten $24$-cells. In analogy with the classical Hopf
fibration $S^7\to S^4$, which slices the unit sphere of $\bbH^2$ into
great three-spheres, the construction slices the root system $R(E_8)$
into ten root systems of type $D_4$, and it turns out that the two
slicings are literally the same.

\subsection{Quaternionic coordinates and the binary tetrahedral group}

We work in the standard model~\eqref{eq:E8-defn} and identify $\bbR^8$
with $\bbH\times\bbH$ by writing a vector $x$ as a pair $(a,b)$ of
quaternions, with $a=x_1+x_2i+x_3j+x_4k$ and $b=x_5+x_6i+x_7j+x_8k$. With
this identification the squared length of $(a,b)$ is $|a|^2+|b|^2$, and
the inner product is $\langle(a,b),(a',b')\rangle=
\Re(a\bar a'+b\bar b')$. We recall that the \emph{Lipschitz order} is
$\bbZ\langle1,i,j,k\rangle$, that the \emph{Hurwitz order} is its
extension by $h=\frac12(1+i+j+k)$, and that the group of units of the
Hurwitz order is the \emph{binary tetrahedral group}
\begin{equation}\label{eq:2T}
  \twoT \;=\; \{\pm1,\pm i,\pm j,\pm k\}\;\cup\;
  \bigl\{\tfrac12(\pm1\pm i\pm j\pm k)\bigr\},
\end{equation}
of order $24$, which contains the quaternion group
$Q_8=\{\pm1,\pm i,\pm j,\pm k\}$ of Lipschitz units as a normal
subgroup~\cite{ConwaySmith}. The $24$ elements of $\twoT$ are the vertices
of a $24$-cell inscribed in the unit sphere $S^3$.

The two quaternionic factors $\bbH\times\{0\}$ and $\{0\}\times\bbH$ each
contain a copy of the root system $D_4$ inside $R(E_8)$, namely
\begin{equation}\label{eq:pure-D4}
  B_0 \;=\; \{\,(\pm e_a \pm e_b, 0) : 1 \le a < b \le 4 \,\},
  \qquad
  B_\infty \;=\; \{\,(0, \pm e_a \pm e_b) : 5 \le a < b \le 8 \,\},
\end{equation}
with $24$ elements each, where we have used, with a certain abuse of
language, the coordinate vectors $e_a$ of $\bbR^8$ inside the pairs. The
sum $D_4\oplus D_4$ is a familiar maximal-rank subsystem of
$D_8\subset E_8$, in the spirit of the classification of Borel and de
Siebenthal~\cite{BorelDeSiebenthal}. The remaining $192$ roots have both
quaternionic components different from zero: they are the $64$ roots
$\pm e_a\pm e_b$ with $a\le4<b$, which we call \emph{mixed}, and the
$128$ half-integral roots.

The construction rests on the following elementary parity property of
the half-integral units of $\twoT$.

\begin{lemma}\label{lem:parity}
For every $q=\frac12(\pm1\pm i\pm j\pm k)$ and every $s\in Q_8$, the
quaternion $qs$ is again of the form $\frac12(\pm1\pm i\pm j\pm k)$, and
the numbers of minus signs of $q$ and of $qs$ have the same parity.
\end{lemma}

\begin{proof}
Right multiplication by $s$ is an isometry permuting the coordinates up
to sign, so $qs$ is again a half-integral unit. For $s=-1$ all four signs
change, which does not alter the parity. For $s=i$ we have
\begin{equation}\label{eq:right-i}
  (x_1+x_2i+x_3j+x_4k)\,i \;=\; -x_2+x_1i+x_4j-x_3k,
\end{equation}
so that the coordinates are permuted by a product of two transpositions
and exactly two of them change sign; since every coordinate of $q$ is
$\pm\frac12$, the number of minus signs changes by an even number. The
cases $s=j$ and $s=k$ are identical up to a cyclic permutation of
$i,j,k$, and the general case follows since $Q_8$ is generated by $i$
and $j$.
\end{proof}

\subsection{Ten twenty-four-cells}

The diagonal action of $\twoT$ on $\bbH\times\bbH$ is defined by
$q\cdot(a,b)=(qa,qb)$. The orbit of the pair $(1,s)$, with $s\in Q_8$, is
the set
\begin{equation}\label{eq:orbit-block}
  B_s \;=\; \bigl\{\, (q,\, q\,s) \,:\, q \in \twoT \,\bigr\},
\end{equation}
and the next theorem is the central construction of the paper.

\begin{theorem}\label{thm:F}
The $240$ roots of $E_8$ admit the partition into ten $D_4$ root
subsystems, equivalently into the vertex sets of ten $24$-cells,
\begin{equation}\label{eq:hopf-decomp}
  R(E_8) \;=\; B_0 \;\sqcup\; B_\infty \;\sqcup\;
  \bigsqcup_{s \in Q_8} B_s ,
\end{equation}
where $B_0$, $B_\infty$ are the blocks~\eqref{eq:pure-D4} and $B_s$ are
the diagonal $\twoT$-orbits~\eqref{eq:orbit-block}. Each block lies in a
four-dimensional subspace of $\bbR^8$, and the blocks $B_s$ are the
images of $\twoT$ under the linear maps $a\mapsto(a,as)$.
\end{theorem}

\begin{proof}
We first show that each $B_s$ is contained in $R(E_8)$. The element
$(q,qs)$ has squared length $|q|^2+|qs|^2=2$. If $q\in Q_8$, then also
$qs\in Q_8$, and $(q,qs)$ is a mixed root $\pm e_a\pm e_b$ with
$a\le4<b$. If $q$ is half-integral, then so is $qs$, and $(q,qs)$ has all
coordinates equal to $\pm\frac12$; its coordinate sum is $4-m$, where $m$
is the total number of minus signs, and $m$ is even by
Lemma~\ref{lem:parity}, so that $(q,qs)\in E_8$ by~\eqref{eq:E8-defn}.

Next, the blocks are pairwise disjoint. The elements of $B_0$ and
$B_\infty$ have one vanishing component, while those of $B_s$ have none.
If $(q,qs)=(q',q's')$ then $q=q'$ from the first component and hence
$s=s'$. Since there are ten blocks of $24$ elements, their union has
$240=|R(E_8)|$ elements and therefore coincides with $R(E_8)$. It is
worth noting that, as $q$ runs over $\twoT$, the eight blocks $B_s$
contain $8$ mixed roots and $16$ half-integral roots each, in accordance
with the counts $8\cdot8=64$ and $8\cdot16=128$.

Finally, each block is a $D_4$ root system. For $B_0$ and $B_\infty$
this holds by definition. For $B_s$, consider the linear map
$\varphi_s(a)=(a,as)$, which multiplies lengths by $\sqrt2$, and the left
multiplication $\lambda(a)=(1+i)\,a$, which also multiplies lengths by
$\sqrt2$. The map $\lambda$ sends $\twoT$ into the elements of norm two of
the Hurwitz order, which are exactly the $24$ quaternions
$\pm e_a\pm e_b$ forming the root system $D_4$; being injective, it is a
bijection. Hence $\varphi_s\circ\lambda^{-1}$ is an isometry of the
four-dimensional subspace $\bbH\times\{0\}$ onto the subspace
$\varphi_s(\bbH)$ carrying the $D_4$ root system $B_0$ onto $B_s$.
Since the reflections in the roots of $B_s$ preserve $\varphi_s(\bbH)$,
the block $B_s$ is a root subsystem of $R(E_8)$ of type $D_4$, i.e. the
vertex set of a $24$-cell.
\end{proof}

As a consistency check, the inner products within a block are given by
\begin{equation}\label{eq:bs-inner}
  \langle (q, qs),\, (q', q's)\rangle
  \;=\; \Re\bigl(q\,\overline{q'}\bigr) + \Re\bigl(q\,s\,\overline{s}\,\overline{q'}\bigr)
  \;=\; 2\,\Re\bigl(q\,\overline{q'}\bigr),
\end{equation}
so that, seen from any of its points, each block exhibits the inner
products $2,1,0,-1,-2$ with multiplicities $1,8,6,8,1$, i.e. the
distribution of a $D_4$ root system. The decomposition, together with a
hash of each block and these multisets, is recorded in the certificate
\cert{gosset_hopf_10_24cells.json}. The only datum needed to write down
the decomposition is a Lipschitz unit $s\in Q_8$, and in our humble
opinion this makes~\eqref{eq:hopf-decomp} the most compact closed form of
the ten-$24$-cell decomposition.

\subsection{The decomposition as a discrete Hopf fibration}

The reason why the diagonal action of $\twoT$ produces such a clean
partition becomes transparent once the decomposition is compared with the
quaternionic Hopf map~\cite{Hopf1935}. Since the action is by left
multiplication, the natural invariant of a pair $(a,b)$ is the
\emph{right} quotient $a^{-1}b$; we therefore consider the map
\begin{equation}\label{eq:hopf-map}
  \eta\colon \bbH^2\setminus\{0\}\longrightarrow \bbH\cup\{\infty\},
  \qquad
  \eta(a,b) \;=\;
  \begin{cases}
    a^{-1}b, & a\neq0,\\
    \infty,  & a=0,
  \end{cases}
\end{equation}
which is constant on the orbits of the diagonal left action of the unit
quaternions $S^3$, because $(qa)^{-1}(qb)=a^{-1}b$. Composed with the
inverse stereographic projection
\begin{equation}\label{eq:stereo}
  \sigma(u) \;=\; \Bigl(\frac{2u}{1+|u|^2},\ \frac{|u|^2-1}{1+|u|^2}\Bigr)\in\bbH\times\bbR=\bbR^5,
  \qquad \sigma(\infty)=(0,1),
\end{equation}
the map $\eta$ restricted to the sphere $S^7$ becomes the classical Hopf
fibration $S^7\to S^4$, whose fibres are great three-spheres.

\begin{theorem}\label{thm:G}
The image of $R(E_8)$ under the Hopf map $\eta$ consists of the ten
points $\{0,\infty\}\cup Q_8$, and the ten fibres of $\eta$ restricted to
$R(E_8)$ are exactly the blocks of Theorem~\ref{thm:F}:
\begin{equation}\label{eq:fibres}
  \eta^{-1}(0)\cap R(E_8) = B_0,\qquad
  \eta^{-1}(\infty)\cap R(E_8) = B_\infty,\qquad
  \eta^{-1}(s)\cap R(E_8) = B_s\quad (s\in Q_8).
\end{equation}
Under the stereographic projection~\eqref{eq:stereo} the ten base points
are mapped to the ten vertices $\pm\varepsilon_1,\dots,\pm\varepsilon_5$
of the regular cross-polytope in $\bbR^5$, and each block is the vertex
set of a $24$-cell inscribed in the great three-sphere of radius
$\sqrt2$ lying over its base point.
\end{theorem}

\begin{proof}
If $(a,0)\in B_0$ then $\eta(a,0)=0$, if $(0,b)\in B_\infty$ then
$\eta(0,b)=\infty$, and $\eta(q,qs)=q^{-1}qs=s$ for every element of
$B_s$. Thus each block is contained in a single fibre and distinct blocks
lie in distinct fibres; since the blocks cover $R(E_8)$ by
Theorem~\ref{thm:F}, the image $\eta(R(E_8))$ is the set of ten points
$\{0,\infty\}\cup Q_8$ and the fibres are exactly the blocks.
By~\eqref{eq:stereo} we have $\sigma(0)=(0,-1)$, $\sigma(\infty)=(0,1)$
and $\sigma(s)=(s,0)$ for $|s|=1$; as $s$ runs over the eight units
$\pm1,\pm i,\pm j,\pm k$, the points $(s,0)$ are the vectors
$\pm\varepsilon_1,\dots,\pm\varepsilon_4$ of $\bbR^5$, while
$(0,\pm1)=\pm\varepsilon_5$. Finally, the fibre of the Hopf fibration over
$\eta=s$ in the sphere of radius $\sqrt2$ is the great three-sphere
$\{(a,as):|a|=1\}$ of the subspace $\varphi_s(\bbH)$, and similarly for
the fibres over $0$ and $\infty$; by Theorem~\ref{thm:F} the corresponding
block is a $24$-cell inscribed in it.
\end{proof}

Theorem~\ref{thm:G} makes precise, in the coordinates of the standard
model, the picture of the $E_8$ roots as ten $24$-cells lifted from ten
points of $S^4$ that one finds in the work of Dixon~\cite{Dixon}, of
Sadoc and Mosseri~\cite{SadocMosseri1993,SadocMosseri1999} and of
Altschuler and P\'erez-Garrido~\cite{AltschulerPerez}, where the ten
points are taken on the coordinate axes. In the present formulation the
lifting is not an additional choice: the fibres are the orbits of a
finite group, the base points are the units of $Q_8$ together with $0$
and $\infty$, and the whole structure is the discrete shadow of the
action of $S^3$ on $S^7$. Moreover, the same diagonal action echoes
Manton's discrete Hopf bundles~\cite{Manton}, in which a finite set of
$24$ points of $S^3$ plays the role of the total space; here a group of
$24$ unit quaternions plays the role of the structure group. We have not
attempted a block-by-block comparison with the coordinate conventions of
the cited works, which differ from ours; any such comparison would
require fixing an isometry between the respective models of $E_8$.

It is also worth noting that the binary tetrahedral group is a subgroup
of index five of the binary icosahedral group $2I$, which acts on $E_8$
in the icosian model of Conway, Sloane, Moody and
Patera~\cite{ConwaySloane,MoodyPatera}. The diagonal $\twoT$-action of
this section is thus a natural candidate for the restriction of an
icosian construction, a point that we leave for future work.

\section{Computational Certification and Reproducibility}\label{sec:reproducibility}

Although every theorem of this paper has a proof in the text, the
arguments rest on a number of finite verifications, such as the
multiplicative closure of the octavian order, the Gram determinant of its
trace form, and the shell enumerations. In the spirit of verifiable
mathematics, every such verification has been carried out by Python
scripts that use only the standard library and exact arithmetic over
$\bbZ$ and $\bbQ$, with no floating-point operation in any step that
supports a claim. Each script writes a JSON certificate whose header
records the script name, the Python version, the normalisation in use and
the SHA-256 hash of the canonicalised body. The correspondence between
theorems and certificates is summarised in Table~\ref{tab:certificates}.

\begin{table}[ht]
\centering
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{ll}
\toprule
Statement & Certificates \\
\midrule
Theorem~\ref{thm:A} & \cert{independent_verification.json} (section \texttt{octavians}) \\
                    & \cert{e8_octonion_gram.json} (Gram matrix of the standard model) \\
Theorems~\ref{thm:B}, \ref{thm:C} & \cert{e8_theta_shell_counts_N20.json} \\
                    & \cert{e8_primitive_shell_counts_N20.json} \\
Theorem~\ref{thm:D} & \cert{elte_421_shell1.json}, \cert{elte_241_shell2.json} \\
                    & \cert{elte_e8shell3.json}, \cert{elte_142_primitive_shell4.json} \\
                    & \cert{independent_verification.json} (section \texttt{fundamental\_weights}) \\
Theorem~\ref{thm:E} & \cert{independent_verification.json} (section \texttt{shell\_orbits}) \\
Theorems~\ref{thm:F}, \ref{thm:G} & \cert{gosset_hopf_10_24cells.json} \\
                    & \cert{independent_verification.json} (section \texttt{hopf}) \\
\bottomrule
\end{tabular}
\caption{\emph{This table summarizes the correspondence between the
statements of the paper and the exact-arithmetic certificates of the
supplement.}}\label{tab:certificates}
\end{table}

The certificates are produced by the scripts \cert{01_build_e8_shells.py},
\cert{03_identify_elte_shells.py}, \cert{05_identify_shell_3.py},
\cert{07_decompose_gosset_10_24cells.py} and
\cert{08_independent_verification.py}. The last one is an independent,
self-contained re-implementation, written for this version of the paper,
that rechecks every numerical claim from scratch: the octavian order of
Definition~\ref{def:octavians} and the failure of Kirmse's choice, the
coordinates and orbits of the fundamental weights~\eqref{eq:weights}, the
orbit decomposition of the shells up to $n=8$, the parity
Lemma~\ref{lem:parity}, the partition~\eqref{eq:hopf-decomp} and the
fibres~\eqref{eq:fibres}. The complete run takes less than two minutes on
a standard desktop computer. The scripts \cert{01}--\cert{07} work in the
standard model~\eqref{eq:E8-defn} with roots of squared length two, while
\cert{08} also builds the octonion multiplication explicitly. A file of
SHA-256 checksums of all the supplementary files is provided.

\section{Conclusions and Future Developments}\label{sec:conclusion}

In this work we followed the norm shells of the octavian order, an
explicit order of integral octonions isometric to $E_8$, and showed that
the first layers of this tower are single orbits of the Weyl group,
realising in turn the Gosset polytope $4_{21}$, the Elte polytopes
$2_{41}$ and $1_{42}$ and the rectified Gosset polytope. Pushing the
analysis up to the eighth shell, we found that the seventh shell is the
first whose primitive part splits into two orbits. On the geometric side,
we gave a closed form of the decomposition of $4_{21}$ into ten
$24$-cells, parameterised by the eight units of the quaternion group, and
we showed that its blocks are exactly the fibres of the quaternionic Hopf
map over the ten vertices of a five-dimensional cross-polytope.

It is mesmerizing how much of the geometry of $E_8$ is already encoded in
the Eisenstein series $1+240\sum\sigma_3(n)q^n$: its first coefficients
are the vertex counts of four historical polytopes, and the simple
positivity of the inverse Cartan matrix is enough to turn these
numerical coincidences into theorems. Equally striking is the fact that
the ten-$24$-cell decomposition, which in the literature appears through
several different constructions, is captured by a single group of $24$
unit quaternions acting diagonally, and that the Hopf fibration is not
an analogy but the very map that separates the blocks.

Several directions of further investigation suggest themselves. It would
be definitely interesting to determine how many $\WE$-orbits of
decompositions of $R(E_8)$ into ten $D_4$ subsystems exist, and whether
each of them contains a representative arising from the diagonal action
of a subgroup of order $24$ of $\mathrm{Spin}(4)\times\mathrm{Spin}(4)$.
On the arithmetic side, the method of Theorem~\ref{thm:E} applies to
every shell, and it would be natural to ask for which $n$ the primitive
shell $\OEprim(n)$ is a single orbit, and whether the answer admits a
description in terms of the arithmetic of $n$ rather than of the Dynkin
diagram. Finally, the binary tetrahedral group sits inside the binary
icosahedral group, and the translation of the Hopf decomposition into the
icosian model of $E_8$, together with the projection
$E_8\to\bbR^4$ of Elser and Sloane~\cite{ElserSloane} that links it to
the geometry of $H_4$-quasicrystals, is the subject of a forthcoming
companion work.

\section*{Declarations}

\subsection*{Use of Generative AI}
This draft was developed, checked and polished with the aid of Claude Opus 5.6 following the specific requests of the Author.

\subsection*{Data and Code Availability}
The supplement, containing all scripts, the JSON certificates and a file of
SHA-256 checksums, is provided as ancillary files with this article.

\subsection*{Reproducibility}
\begin{itemize}[leftmargin=1.25em]
  \item All code and certificates are deposited in the supplement with a README and a file of SHA-256 checksums.
  \item Environment: Python 3.9 or later, standard library only; no external packages, no hardware requirements.
  \item No stochastic components: all computations are deterministic and use exact integer/rational arithmetic.
  \item One-command entry point: the script \texttt{08\_independent\_verification.py} re-derives every numerical claim of the paper in less than two minutes on a desktop CPU; the exact command line is given in the supplement README.
  \item Each certificate records the producing script, the Python version and the SHA-256 hash of its canonical body.
\end{itemize}

\subsection*{Conflicts of Interest}
The author declares no competing interests.

\subsection*{Funding}
This research received no specific funding.


\begin{thebibliography}{99}

\bibitem{AltschulerPerez}
Eric Lewin Altschuler and Antonio P{\'e}rez-Garrido, \emph{A Very Intuitive Geometric Picture of the 24-cell, {$E_8$} and {$\Lambda_{16}$} Lattices Given by Using the {H}opf Maps}, arXiv preprint math/0612728 (2006), \href{https://doi.org/10.48550/arXiv.math/0612728}{doi:\nolinkurl{10.48550/arXiv.math/0612728}}.

\bibitem{Baez}
John C. Baez, The Octonions, \emph{Bulletin of the American Mathematical Society} \textbf{39}, no.~2 (2002), 145--205, \href{https://doi.org/10.1090/S0273-0979-01-00934-X}{doi:\nolinkurl{10.1090/S0273-0979-01-00934-X}}.

\bibitem{BorelDeSiebenthal}
Armand Borel and Jean de Siebenthal, Les sous-groupes ferm{\'e}s de rang maximum des groupes de {L}ie clos, \emph{Commentarii Mathematici Helvetici} \textbf{23} (1949), 200--221.

\bibitem{Bourbaki}
Nicolas Bourbaki, \emph{Groupes et alg{\`e}bres de {L}ie, Chapitres 4, 5 et 6}, Hermann, Paris, 1968.

\bibitem{ConwaySloane}
John H. Conway and Neil J. A. Sloane, \emph{Sphere Packings, Lattices and Groups}, 3rd ed., Grundlehren der mathematischen Wissenschaften 290, Springer, New York, 1999.

\bibitem{ConwaySmith}
John H. Conway and Derek A. Smith, \emph{On Quaternions and Octonions: Their Geometry, Arithmetic, and Symmetry}, A K Peters, Natick, MA, 2003.

\bibitem{Coxeter1946}
H. S. M. Coxeter, Integral {C}ayley Numbers, \emph{Duke Mathematical Journal} \textbf{13}, no.~4 (1946), 561--578.

\bibitem{CoxeterRP}
H. S. M. Coxeter, \emph{Regular Polytopes}, 3rd ed., Dover, New York, 1973.

\bibitem{Dickson1919}
Leonard E. Dickson, On Quaternions and Their Generalization and the History of the Eight Square Theorem, \emph{Annals of Mathematics (2)} \textbf{20}, no.~3 (1919), 155--171.

\bibitem{Dixon}
Geoffrey M. Dixon, \emph{Octonions: {$E_8$} Lattice to {$\Lambda_{16}$}}, arXiv preprint hep-th/9501007 (1995), \href{https://doi.org/10.48550/arXiv.hep-th/9501007}{doi:\nolinkurl{10.48550/arXiv.hep-th/9501007}}.

\bibitem{ElserSloane}
Veit Elser and Neil J. A. Sloane, A Highly Symmetric Four-Dimensional Quasicrystal, \emph{Journal of Physics A: Mathematical and General} \textbf{20} (1987), 6161--6168.

\bibitem{Elte1912}
Emanuel Lodewijk Elte, \emph{The Semiregular Polytopes of the Hyperspaces}, Hoitsema, Groningen, 1912.

\bibitem{Gosset1900}
Thorold Gosset, On the Regular and Semi-Regular Figures in Space of n Dimensions, \emph{Messenger of Mathematics} \textbf{29} (1900), 43--48.

\bibitem{Hopf1935}
Heinz Hopf, {\"U}ber die {A}bbildungen von {S}ph{\"a}ren auf {S}ph{\"a}ren niedrigerer {D}imension, \emph{Fundamenta Mathematicae} \textbf{25} (1935), 427--440.

\bibitem{Humphreys}
James E. Humphreys, \emph{Reflection Groups and {C}oxeter Groups}, Cambridge Studies in Advanced Mathematics 29, Cambridge University Press, Cambridge, 1990.

\bibitem{Manton}
Nicholas S. Manton, Connections on Discrete Fibre Bundles, \emph{Communications in Mathematical Physics} \textbf{113} (1987), 341--351, \href{https://doi.org/10.1007/BF01223516}{doi:\nolinkurl{10.1007/BF01223516}}.

\bibitem{MoodyPatera}
Robert V. Moody and Ji{\v{r}}{\'{i}} Patera, Quasicrystals and Icosians, \emph{Journal of Physics A: Mathematical and General} \textbf{26} (1993), 2829--2853.

\bibitem{SadocMosseri1993}
Jean-Fran{\c c}ois Sadoc and R{\'e}my Mosseri, The {$E_8$} Lattice and Quasicrystals: Geometry, Number Theory and Quasicrystals, \emph{Journal of Physics A: Mathematical and General} \textbf{26} (1993), 1789--1809.

\bibitem{SadocMosseri1999}
Jean-Fran{\c c}ois Sadoc and R{\'e}my Mosseri, \emph{Geometrical Frustration}, Cambridge University Press, Cambridge, 1999.

\bibitem{Serre}
Jean-Pierre Serre, \emph{A Course in Arithmetic}, Graduate Texts in Mathematics 7, Springer, New York, 1973.

\bibitem{Viazovska}
Maryna S. Viazovska, The Sphere Packing Problem in Dimension 8, \emph{Annals of Mathematics (2)} \textbf{185}, no.~3 (2017), 991--1015, \href{https://doi.org/10.4007/annals.2017.185.3.7}{doi:\nolinkurl{10.4007/annals.2017.185.3.7}}.

\end{thebibliography}
\end{document}